\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\HL}{\operatorname{HL}}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\thetitle}{Counting Hodge Classes in the Flux Landscape: A Counterexample to Conjecture 1 of Grimm and Monnee}
\newcommand{\theauthors}{Christopher D. Long}
\hypersetup{pdftitle={\thetitle},pdfauthor={\theauthors}}
\title{Counting Hodge Classes in the Flux Landscape:\\
A Counterexample to Conjecture 1 of Grimm and Monnee}
\author{\theauthors}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For polarized variations of even weight and level at least three, Grimm and Monnee conjectured a subpolynomial bound for the number of pairs $(z,v)$ with $Q(v,v)=L$, where $z$ is isolated in the locus of extra Hodge tensors and $v$ is an integral Hodge class over $z$. We construct a level-three pencil of sextic fourfolds with a single such base point. Six disjoint planes on the Fermat fiber give at least $c\sqrt L$ pairs for infinitely many $L$. Using the full primitive Hodge lattice, we show that the count is of order $L^{1749/2}$ for every sufficiently large even $L$, even if we require $v$ to be indivisible. The count vanishes for odd $L$. We compute the determinant $2^{1699}3^{1282}$ and give asymptotic formulas for both counts with explicit local densities and error $O_\varepsilon(L^{875/2+\varepsilon})$.
\end{abstract}

\section{The counting problem}\label{sec:six}
Let $V$ be a polarized integral variation of Hodge structure of weight four on a smooth connected complex algebraic variety $M$. Write $\HL(M,V^\otimes)$ for the locus of points with extra Hodge tensors relative to a very general fiber. For the polarization $Q$ put $q(v)=Q(v,v)$. For positive integers $L$ define
\begin{equation}\label{eq:count}
 N(L)=\#\{(z,v): z\text{ isolated in }\HL(M,V^\otimes),\
 v\in V_{z,\Z}\cap V_z^{2,2},\ q(v)=L\}.
\end{equation}
Grimm and Monnee~\cite[p.~23, Conjecture~1, (4.1)--(4.2)]{GM} predict that at level at least three, $N(L)=O_\varepsilon(L^\varepsilon)$ for every $\varepsilon>0$. Their formulation applies to all even weights. We disprove it in weight four.

The distinction between a point and a pair is essential. The isolation condition is on $z$, while the count takes place in the total space of the Hodge bundle. A local flat trivialization distinguishes all the integral vectors over $z$. Equivalently, in the universal-cover description, a deck transformation identifying two vectors over the same chosen lift of $z$ would have to fix the lift and hence be the identity.

\begin{theorem}\label{th:main}
There is a smooth family of sextic fourfolds over a connected Zariski open subset $M\subset\PP^1_\C$ whose primitive middle variation has level three and $\HL(M,V^\otimes)=\{o\}$. The fourfold at $o$ is the Fermat sextic. For each integer $B\ge1$ there is an integer $L$ with $126B^2\le L<504B^2$ and $N(L)\ge B/9$. In particular $N(L)\gg\sqrt L$ for infinitely many $L$.
\end{theorem}

Let $N_{\rm ind}(L)$ count the pairs in~\eqref{eq:count} for which $v$ is indivisible in the integral cohomology modulo torsion. We reserve the word \emph{primitive} for the Lefschetz condition $v\perp h^2$, where $h$ is the hyperplane class.

\begin{theorem}\label{th:growth}
For the family of Theorem~\ref{th:main}, $N(L)=0$ for odd $L$. There are constants $c,C>0$ such that for every sufficiently large even integer $L$,
\begin{equation}\label{eq:growth}
 cL^{1749/2}\le N_{\rm ind}(L)\le N(L)\le CL^{1749/2}.
\end{equation}
\end{theorem}

\paragraph{Relation to earlier work.}
Urbanik~\cite[\S1.3, Theorem~1.10 and Corollary~1.12]{Urbanik} proves a subpolynomial bound when the generic adjoint group is $\Q$-simple. His formulation sums degrees of special subvarieties admitting a defining tensor of bounded complexity. Multiple witnesses for the same subvariety contribute its degree only once. In our example at most one base point contributes for any $L$. Theorem~\ref{th:asym} below gives the full asymptotic for the pair count and its indivisible subcount.

\section{Six planes and a pencil}\label{sec:isolation}
\paragraph{The count at the Fermat point.}
Let $X\subset\PP^5$ have equation $\sum_{i=0}^5 x_i^6=0$. Label the roots of $t^6=-1$ by $\alpha_0,\ldots,\alpha_5$. Take the six planes $P_j$ defined by $x_{2i}=\alpha_j x_{2i+1}$ for $0\le i\le2$. Two such planes are disjoint, since their common equations force all coordinates to vanish. The normal sequence gives
\[
 c(N_{P_j/X})=(1+h)^3/(1+6h),\qquad P_j^2=3-18+36=21.
\]
Each plane has degree one. The differences $P_0-P_1$, $P_2-P_3$, $P_4-P_5$ are therefore integral classes of type $(2,2)$ orthogonal to $h^2$, hence primitive by weak Lefschetz. Their Gram matrix is $42I_3$.

For each integer $B\ge1$, taking the three coefficients in $[B,2B)\cap\Z$ gives $B^3$ distinct vectors of square $42s$ with $3B^2\le s<12B^2$. There are at most $9B^2$ possible integers $s$, so some $L=42s$ occurs at least $B/9$ times. Thus $L\to\infty$ and $B/9\ge\sqrt L/(9\sqrt{504})$. Once we construct the family, this contradicts the conjecture already for $\varepsilon=1/4$.

\paragraph{The universal family.}
Let $U\subset\PP^{461}$ parametrize smooth sextic fourfolds, with $o$ representing $X$. Take $V$ to be the primitive fourth cohomology modulo torsion with its cup product polarization. We will show that a very general line through $o$ meets $\HL(U,V^\otimes)$ only finitely often.

\paragraph{Tensor conventions.}
Grimm and Monnee~\cite[Appendix~A]{GM} allow tensors of type $(p,p)$, whereas Baldi, Klingler and Ullmo~\cite[\S1.1]{BKU} use rational tensors of type $(0,0)$. These conventions give the same exceptional locus. In a local flat marking let $t$ be a nonzero rational tensor in a pure tensor construction $T$ of weight $2p$, of type $(p,p)$ at the point in question. For the induced flat polarization $A$ on $T$ consider
\[
 e_t(x)=\frac{A(x,t)}{A(t,t)}t\ \in T,\qquad e_t\in\operatorname{End}(T).
\]
The denominator is locally constant and nonzero by polarization. The projector is of type $(0,0)$ exactly where $t$ has type $(p,p)$. Indeed its image would be a rational Hodge line, hence of middle type by conjugation. Conversely, a Hodge line splits orthogonally. Thus a new tensor gives a new projector. The reverse inclusion uses $p=0$. Direct sums can be treated componentwise, and clearing denominators preserves the jump.

\paragraph{Universal level.}
The connected algebraic monodromy group is $\mathrm{SO}(V,Q)$ by hypersurface monodromy~\cite{Beauville} (see also~\cite[\S9.1, Remark~9.1]{BKU}). It lies in the derived generic Mumford--Tate group~\cite[Theorem~1]{Andre}, which lies in $\mathrm{SO}(V,Q)$ by polarization. The adjoint group is simple. Adjunction gives $h^{4,0}=1$, and $h^{3,1}=426$ as computed below. The Hodge Lie algebra $\mathfrak g\simeq(\bigwedge^2 V)(4)$ satisfies
\[
 \mathfrak g^{4,-4}=\bigwedge^2 V^{4,0}=0,\qquad
 \dim\mathfrak g^{3,-3}=\dim(V^{4,0}\wedge V^{3,1})=426
\]
with the twist understood. Thus the level is three~\cite[Definitions~4.13 and~4.15]{BKU}.

\paragraph{The two parts of the locus.}
By the theorem of Cattani, Deligne and Kaplan~\cite{CDK}, in the form~\cite[Theorem~1.1]{BKU}, the full exceptional locus is a countable union of strict closed irreducible special subvarieties. The union $P$ of those of positive period dimension is closed algebraic by Baldi, Klingler and Ullmo~\cite[Theorem~1.5 and Corollary~1.6]{BKU}. Here the simple adjoint group makes positive period dimension equivalent to factorwise positive period dimension. The set $P$ is proper since countably many proper closed subvarieties cannot cover $U$ over $\C$.

For a smooth sextic $Y=\{f=0\}$, Griffiths' residue description~\cite{Griffiths} identifies $H^{3,1}(Y)$ with the degree-six part of the Jacobian ring of $f$. Differentiating the top residue in a sextic direction $g$ replaces $1/f$ by $-g/f^2$. Thus the differential of the lifted top period line is, up to sign and a choice of generator, the quotient map from sextics modulo $f$ to this graded piece. The six partial derivatives form a regular sequence of quintics by smoothness. There are no linear syzygies, and Euler's identity puts $f$ in the Jacobian ideal. The rank is therefore $\binom{11}{5}-36=426$.

On a zero-period special subvariety $Z$, the local period lift takes values in a discrete arithmetic orbit. It is locally constant, so the tangent space at any smooth point of $Z$ lies in the $35$-dimensional kernel just computed. In particular $\dim Z\le35$.

Project each such $Z\setminus\{o\}$ from $o$ to the space $\PP^{460}$ of directions. Each image has closure of dimension at most $35$. Avoid these closures individually and the closed set of lines contained in $\overline P$. The latter is proper since we may join $o$ to a point outside $\overline P$. Over $\C$ the remaining directions meet every nonempty Zariski open set. Each such line meets $\overline P$ finitely and the zero-period subvarieties only possibly at $o$. In particular, the intersection with the full exceptional locus is finite. Countability alone would not exclude accumulation.

\section{Monodromy of a pencil through a fixed point}\label{sec:mono}
Let $\Delta=\PP^{461}\setminus U$ be the reduced discriminant hypersurface. Its projection from $o$ is finite and surjective. Indeed it is projective and every line through $o\notin\Delta$ meets $\Delta$ in a nonempty finite set. In characteristic zero the projection is generically \'etale. Removing the branch locus and the image of the singular locus gives a nonempty open set $B$ of transverse directions. For $b\in B$ put $C_b=\ell_b\cap U$ and consider
\[
 I_B=\{(b,y): b\in B,\ y\in C_b\},\qquad r(b,y)=b,\quad f(b,y)=y.
\]
The map $r$ is a topological fiber bundle. In a local trivialization of the projective lines the punctures move in disjoint disks away from $o$, so isotopies in these disks trivialize the complements. There is a section $s(b)=(b,o)$.

Fix $b$ and take $y\in C_b\setminus\{o\}$. Off the section, $f$ is an isomorphism onto the open set $W\subset U\setminus\{o\}$ of points with direction in $B$. Stratify $U\setminus W$ by smooth strata of real codimension at least two. By transversality, every loop in $U$ based at $y$ can be perturbed into $W$ relative to its endpoints. Hence $f_*$ is surjective at $(b,y)$. A path from $o$ to $y$ in $C_b$ and its lift in the fiber transport this surjectivity to $s(b)$.

For $\gamma\in\pi_1(I_B,s(b))$, exactness of the homotopy sequence puts $\gamma\,s_*(r_*\gamma)^{-1}$ in the image of $\pi_1(C_b,o)$. Since $f\circ s$ is constant, this element has image $f_*\gamma$. Consequently $\pi_1(C_b,o)\to\pi_1(U,o)$ is onto.

\newpage
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
Choose $b\in B$ avoiding the closed sets of Section~\ref{sec:isolation}. The curve has the universal monodromy image. It meets the universal Hodge-generic set, so the maximum of the fiber Mumford--Tate dimensions on $C_b$ equals that on $U$. At a common Hodge-generic point the Hodge Lie algebras of the two monodromy groups therefore agree, so the curve also has level three. By the maximal-dimension criterion~\cite[\S4.2]{BKU},
\[
 \HL(C_b,V^\otimes)= C_b\cap\HL(U,V^\otimes).
\]
At $o$ a plane difference from Section~\ref{sec:isolation} gives a Hodge line and its projector. At a Hodge-generic point the standard representation of $\mathrm{SO}(V,Q)$ has no invariant line. Thus $o$ is exceptional. Delete the finitely many other exceptional points to obtain $M$. This preserves the generic group and the monodromy image, since loops can be moved off the deleted points. The six-plane count in Section~\ref{sec:isolation} now applies on the same $M$ for every $L$.
\end{proof}

\paragraph{A second proof that the connected monodromy group is full.}
The equality of exceptional loci uses only the common maximum of the Mumford--Tate dimensions. Hence we can establish the jump at $o$ before computing the monodromy of the curve. At a common Hodge-generic point the derived Mumford--Tate group is $\mathrm{SO}(V,Q)$. The connected algebraic monodromy of the curve is normal in this simple group~\cite[Theorem~1]{Andre}. If trivial, the monodromy image would be finite. On a finite \'etale cover killing it, the fixed part theorem~\cite[Theorem~11]{PS} would identify each fiber with the same Hodge structure of global flat sections. This contradicts the jump. Hence the connected group is full, which suffices for the level calculation. 
\paragraph{Scope.}
Isolation holds on the chosen pencil. The direction is very general over $\C$, and the argument supplies no explicit pencil over a number field. The base has dimension one, so this example does not address the dimension thresholds in the generalized tadpole conjecture~\cite[\S4.3, Conjecture~3]{GM}. We make no claim about stabilization in the full moduli space or physical flux quantization.

\section{The primitive Hodge lattice}\label{sec:growth}
Since $o$ is the only exceptional point, $N(L)$ is the representation number of $L$ in a single positive definite lattice. We first construct eight orthogonal classes of equal square and then control the congruence conditions in their orthogonal complement.

\paragraph{Rank of the lattice.}
Let $\Lambda=V_{o,\Z}\cap H^{2,2}(X)$. We recall the Fermat residue calculation~\cite[\S\S2.1--2.2]{BF}. A residue basis of primitive cohomology over $\C$ has indices $0\le\beta_i\le4$ with $\sum_i\beta_i=6k$ and type $(4-k,k)$. In particular
\[
 h^{2,2}_{\prim}=[t^{12}](1+t+\cdots+t^4)^6
 =\binom{17}{5}-6\binom{12}{5}+15\binom{7}{5}=1751.
\]
The diagonal automorphism group $(\mu_6)^6/\mu_6$ acts on rational cohomology. Each residue spans a distinct character line with indices $(\beta_i+1)_i$ modulo six. The projectors have coefficients in $\Q(\zeta_6)$, whose nontrivial automorphism sends $\beta_i$ to $4-\beta_i$. This preserves the set with $k=2$. The sum of the corresponding projectors is rational, so the primitive $(2,2)$ space is defined over $\Q$. Thus $\Lambda$ has rank $1751$ and is positive definite by polarization.

\paragraph{Parity.}
The tangent sequence gives $c(TX)=(1+h)^6/(1+6h)$, so $c_1=0$ and $c_2=15h^2$. In particular $X$ is spin, with $p_1(TX)/2=-c_2$. The Wu formula for a spin eight-manifold~\cite[(3.5)]{Witten} gives
\[
 q(v)\equiv Q(v,-15h^2)=0\pmod 2\qquad(v\in\Lambda).
\]
This proves the odd case of Theorem~\ref{th:growth}.

\paragraph{Orthogonal classes.}\label{sec:planes}
For $a\in\{0,\ldots,5\}^3$ let $R_a$ be the plane $x_{2j}=\alpha_{a_j}x_{2j+1}$ for $0\le j\le2$. We show by induction that the intersection number of two planes depends only on the number $m$ of matching labels. Write it as $I_m$. Disjointness gives $I_0=0$. For $1\le m\le3$, vary one matching entry over its six values. The sum of the six planes has class $h^2$ since the two fixed equations cut out their union with multiplicity one by factorization of the remaining binary sextic. Intersecting with the other plane determines $I_m$ by $I_m+5I_{m-1}=1$. Thus $(I_0,I_1,I_2,I_3)=(0,1,-4,21)$.

For $u\in\{1,2\}^3$ set
\[
 D_u=\sum_{e\in\{0,1\}^3}(-1)^{e_0+e_1+e_2}R_{2u+e}.
\]
The coefficients sum to zero, so $D_u\in\Lambda$. For distinct $u,u'$ some coordinate uses disjoint pairs of labels. Alternating in that coordinate therefore gives zero pairing. For each $u$, grouping the terms by the number of matching coordinates gives
\[
 q(D_u)=8(I_3-3I_2+3I_1-I_0)=288.
\]
Relabel these eight classes $d_1,\ldots,d_8$. Put
\[
 K=\{w\in\Lambda:Q(w,d_j)=0\text{ for }1\le j\le8\}.
\]
The eight integral equations are independent, so $K$ has rank $1751-8=1743$. We do not need the sublattice spanned by the $d_j$ to be saturated.

\paragraph{Congruences in the complement.}
For $0\le i<4$ put $E_i=R_{(0,0,i)}-R_{(0,0,4)}$. The first label of a plane in any $D_u$ is at least two. Thus alternating in that label cancels the pairing with each $E_i$, so $E_i\in K$. The intersection numbers above give $Q(E_i,E_j)=25(1+\delta_{ij})$. Write
\begin{equation}\label{eq:F}
 F(x)=\tfrac12 q\left(\sum_{i=0}^3x_iE_i\right)
 =25\left(\sum_i x_i^2+\sum_{i<j}x_ix_j\right).
\end{equation}

For every even residue $L$ modulo $288$ we claim that there exists $w_0\in K$ satisfying
\begin{equation}\label{eq:lift}
 q(w_0)\equiv L\pmod{288},\qquad
 \text{for each }p\in\{2,3\}\text{ some }i\text{ satisfies }p\nmid Q(w_0,E_i).
\end{equation}
Indeed, the following vectors represent the indicated values of $F$ modulo $p$.
\begin{center}
\begin{tabular}{cccc}
\toprule
$p$ & $F\equiv0$ & $F\equiv1$ & $F\equiv2$\\
\midrule
$2$ & $(1,1,1,0)$ & $(1,0,0,0)$ & ---\\
$3$ & $(1,1,0,0)$ & $(1,0,0,0)$ & $(1,-1,1,-1)$\\
\bottomrule
\end{tabular}
\end{center}
Each vector has a partial derivative $\partial_i F=25(x_i+\sum_j x_j)$ nonzero modulo $p$. Adding $a p^j$ to that coordinate changes $F$ by $a p^j\partial_i F$ modulo $p^{j+1}$ for $j\ge1$. Thus we can lift to any prescribed next digit, retaining the nonzero derivative. Lift to $F(x)\equiv L/2$ modulo $16$ and $9$ separately, then combine the coordinates by the Chinese remainder theorem. Since $16\cdot9=144$, the vector $w_0=\sum_i x_iE_i$ satisfies~\eqref{eq:lift}, using $Q(w_0,E_i)=\partial_i F(x)$.

\section{Counting indivisible classes}
For $m\ge1$ let $r_8(m)$ count ordered signed representations as a sum of eight squares, and let $r_8^*(m)$ count those with coprime coordinates. By Jacobi's eight-square formula~\cite[Theorem~3.1]{Jacobi},
\[
 r_8(m)=16\sum_{d\mid m}(-1)^{m+d}d^3 .
\]
The term for $d=m$ is positive. For the proper divisors write $d=m/j$. Their total contribution before the factor $16$ is bounded in absolute value by $(\zeta(3)-1)m^3$. Hence
\[
 16(2-\zeta(3))m^3\le r_8(m)\le16\zeta(3)m^3 .
\]
Every representation with a common factor $j\ge2$ comes from a representation of $m/j^2$. Subtracting an upper bound for all such representations gives
\begin{align*}
 r_8^*(m)&\ge r_8(m)-\sum_{\substack{j\ge2\\j^2\mid m}}r_8(m/j^2)\\
 &\ge 16\bigl(2-\zeta(3)\zeta(6)\bigr)m^3.
\end{align*}
The coefficient is positive since integral comparison gives $\zeta(3)<5/4$ and $\zeta(6)<21/20$.

\begin{proof}[Proof of Theorem~\ref{th:growth} for even $L$]
Fix one $w_0$ as in~\eqref{eq:lift} for each even residue class. For a given $L$ choose the corresponding coset $w_0+288K$ and take all $w$ in it with $q(w)\le L/2$. For large $L$ there are $\gg L^{1743/2}$ choices. Indeed, in a fixed basis of $K$ take the coordinates of $(w-w_0)/288$ bounded in absolute value by $\delta\sqrt L$ for sufficiently small fixed $\delta>0$. The finitely many shifts allow a uniform choice of $\delta$ and a common threshold for $L$.

Now $m=(L-q(w))/288$ is an integer at least $L/576$. Each coprime representation $m=\sum_{j=1}^8 b_j^2$ gives
\[
 v=w+\sum_{j=1}^8 b_jd_j,\qquad q(v)=q(w)+288m=L.
\]
The pairings $Q(v,d_j)=288b_j$ determine $b$ and hence $w$. If a prime $p$ divides $v$ in integral cohomology modulo torsion, then $p\mid288$ since the $b_j$ are coprime. But $Q(v,E_i)=Q(w,E_i)\equiv Q(w_0,E_i)\pmod{288}$, and~\eqref{eq:lift} rules out both $2$ and $3$. Thus all these classes are indivisible. We obtain
\[
 N_{\rm ind}(L)\gg L^{1743/2} L^3=L^{1749/2}.
\]

For the upper bound take any $v\in\Lambda$ of square $L$. Put $t_j=Q(v,d_j)$ and $y=288v-\sum_{j=1}^8t_jd_j$. Orthogonality gives
\[
 y\in K,\qquad q(y)+288\sum_{j=1}^8t_j^2=288^2L.
\]
Positive definiteness bounds each coordinate of $y$ in a fixed basis of $K$ by $O(\sqrt L)$, giving $O(L^{1743/2})$ possibilities. For a given $y$, the sum of the eight squares is fixed and at most $288L$. This gives $O(L^3)$ choices by the bound for $r_8$, including the single choice when the sum vanishes. Since $y$ and the $t_j$ determine $v$, the upper bound follows.
\end{proof}

\newpage
\section{An asymptotic formula}\label{sec:asym}
Put $r=1751$ and $f(x)=q(x)/2$ on $\Lambda$. Let $G$ be the Gram matrix of $Q$ in an integral basis of $\Lambda$, so that $f(x)=x^tGx/2$. For $n\ge1$ write
\begin{equation}\label{eq:local}
 \beta_p(n)=\lim_{k\to\infty}p^{-k(r-1)}
 \#\{x\bmod p^k:f(x)\equiv n\bmod p^k\}.
\end{equation}
Define $\beta_p^*(n)$ by the same limit restricted to $x\not\equiv0\bmod p$. The factor of two in $f$ is important at the prime $2$.

\begin{theorem}\label{th:asym}
The primitive Hodge lattice of the Fermat sextic fourfold has determinant
\[
 D=\det G=2^{1699}3^{1282}.
\]
Set $\mathcal C=(2\pi)^{1751/2}/(\Gamma(1751/2)\sqrt D)$. For every $\varepsilon>0$,
\begin{align}
 N(2n)&=\mathcal C\, n^{1749/2}\prod_p\beta_p(n)
       +O_\varepsilon(n^{875/2+\varepsilon}),\label{eq:all}\\
 N_{\rm ind}(2n)&=\mathcal C\, n^{1749/2}\prod_p\beta_p^*(n)
       +O_\varepsilon(n^{875/2+\varepsilon}).\label{eq:ind}
\end{align}
Both products converge absolutely and are bounded above and away from zero uniformly in $n$. Section~\ref{sec:factors} gives finite formulas for every local factor.
\end{theorem}

\paragraph{The analytic argument.}
We prove the asymptotics here, computing $D$ and the local factors in the next two sections. Theorem~\ref{th:growth} is independent of these computations. The theta series of $f$ has weight $r/2$. Its genus average has Fourier coefficient at $n$ given by Siegel's formula~\cite{Siegel}, in the normalization of~\cite[(1)--(2)]{Waibel}. The real factor is the derivative with respect to $n$ of the volume of $f(x)\le n$, namely $\mathcal C n^{r/2-1}$. The difference between the theta series and its genus average is a cusp form. For this fixed lattice, the Petersson estimate~\cite[(3)]{Waibel} bounds its coefficient by
\[
 O_\varepsilon\bigl(n^{r/4-1/2+\varepsilon}(1+n^{1/4})\bigr)
 =O_\varepsilon(n^{875/2+\varepsilon}).
\]
This proves~\eqref{eq:all}.

The lattice $\Lambda$ is saturated in integral cohomology modulo torsion, since it is cut out by rational linear conditions. Thus divisibility can be tested in any basis of $\Lambda$. In~\eqref{eq:local}, substituting $x=py$ in the excluded part gives
\begin{equation}\label{eq:primitive}
 \beta_p^*(n)=\beta_p(n)-\mathbf1_{p^2\mid n}\,p^{-1749}\beta_p(n/p^2),
\end{equation}
where the second term is omitted unless $p^2\mid n$. Indeed for $k\ge3$ each solution modulo $p^{k-2}$ gives $p^r$ choices of $y$ modulo $p^{k-1}$. Now
\[
 N_{\rm ind}(2n)=\sum_{d^2\mid n}\mu(d)N(2n/d^2).
\]
At primes not dividing $d$, multiplication by $d$ preserves the local count after rescaling the target by $d^2$. The main terms therefore factor by~\eqref{eq:primitive}, and $\sum_{d\ge1}d^{-875-2\varepsilon}<\infty$ bounds the loss in the error term. This proves~\eqref{eq:ind}.

\section{Computing the integral lattice}\label{sec:integral}
\paragraph{Projection and saturation.}
Put $H=H^4(X,\Z)/\mathrm{torsion}$, $P=(h^2)^\perp\cap H$ and $W=\Lambda\otimes\Q$. Let $e:P_\Q\to W$ be orthogonal projection and $A=eP$. Taking duals in each rational span, we claim
\begin{equation}\label{eq:intersect}
 A^\vee=P^\vee\cap W,\qquad \Lambda=A\cap A^\vee.
\end{equation}
The first equality follows from $Q(y,ex)=Q(y,x)$ for $y\in W$ and $x\in P$. The lattice $H$ is unimodular by Poincar\'e duality. Pairing with $h^2$ is onto $\Z$ because a plane has degree one. Hence $P^\vee$ is the projection of $H$ to $P_\Q$ (extend an integral functional on the direct summand $P$ to $H$). Since $(h^2)^2=6$, the group $P^\vee/P$ is cyclic of order six, generated by $z=P_0-h^2/6$. Indeed, subtracting a multiple of $P_0$ puts any element of $H$ in $P$, while $6z\in P$ and $Q(z,P_0)=125/6$. Also $z\in W$, so $A^\vee=\Lambda+\Z z$. As $Q(z,z)=125/6$ and $Q(z,\Lambda)\subset\Z$, an element of $A^\vee$ pairs integrally with $A^\vee$ exactly when it lies in $\Lambda$. Dualizing gives~\eqref{eq:intersect}.

\paragraph{A Gram matrix on generators.}
Write $\mathcal G=(\Z/6)^6/\langle(1,\ldots,1)\rangle$ for the diagonal symmetry group, with coordinate generators $u_i$. As in Section~\ref{sec:growth}, the projector $e$ selects exactly
\[
 \mathcal S=\{a\in\{1,\ldots,5\}^6:\ \textstyle\sum_i a_i=18\}.
\]
It is a sum of character idempotents, with coefficients in $6^{-5}\Z$ since each numerator is a rational algebraic integer by conjugation invariance. Thus $A_p=\Lambda_p$ for $p\ge5$ (subscripts denote extension to $\Z_p$). Since $P_p$ is unimodular there and $e$ is self-adjoint, the orthogonal summand $\Lambda_p$ is also unimodular.

By Pham's calculation~\cite{Pham} in the projective form of Looijenga~\cite[Corollary~2.2]{Loo}, the translates of a cycle $\delta$ generate $P$ and satisfy, in the integral group ring,
\[
 \sum_{g\in\mathcal G}Q(\delta,g\delta)\,g=\prod_{i=0}^5(1-u_i).
\]
Here we identify primitive homology with $P$ by Poincar\'e duality, and the intersection sign is $(-1)^{4\cdot5/2}=1$. Put $\xi=\exp(2\pi i/6)$. For $a\in\mathcal S$ the eigenvalue
\[
 w(a)=\prod_{i=0}^5(1-\xi^{a_i})
 =2^{\#\{i:a_i=3\}}3^{\#\{i:a_i=2\ {\rm or}\ 4\}/2}
\]
is positive, since the phases multiply to one by $\sum_i a_i=18$. Fourier inversion gives the Gram entries on the generators $eg\delta$ of $A$ as
\begin{equation}\label{eq:gram}
 6^{-5}\sum_{a\in\mathcal S} w(a)\xi^{a\cdot(g-h)}
 \qquad(g,h\in\mathcal G).
\end{equation}
Inverting characters leaves this formula unchanged. It requires no integral basis of algebraic cycles.

\paragraph{Splitting the calculation.}
For $p=2,3$ put $m=6/p$. Group the characters by $a\bmod m$ up to negation. For each $\{b,-b\}$ sum the distinct character projectors of the subgroup of order $m^5$ corresponding to these residues. The sum is defined over $\Z_p$ by Galois invariance, since $m$ is a unit. These projections are self-adjoint and mutually orthogonal. Restrict~\eqref{eq:gram} to each group separately. Permuting coordinates gives isometric blocks by symmetry.

Take the last coordinate of $g$ zero. Use the $p^5$ translates $g=mx$, $x\in\{0,\ldots,p-1\}^5$, and, if $p=2$ and $b\ne0$, also their shifts by $2e_i$ and $4e_i$ for one $i<5$ with $b_i\ne0$, where $e_i$ is a coordinate vector. Indeed, on the selected characters every prime-to-$p$ translate acts by the same sign for $p=3$, and for $p=2$ and $b\ne0$ each conjugate pair of eigenvalues is realized by one of the three shifts. The trivial residue needs no shifts. The distinct character lines and generation give rank equal to the number of selected characters.

\begin{center}
\small
\begin{tabular}{crrrr@{\qquad}crrrr}
\toprule
$p$ & $b$ & copies & rank & $v_p$ & $p$ & $b$ & copies & rank & $v_p$\\
\midrule
2 & 000000 & 1 & 1 & 1 & 3 & 000000 & 1 & 20 & 4\\
2 & 000012 & 15 & 4 & 0 & 3 & 000011 & 15 & 36 & 18\\
2 & 000111 & 20 & 6 & 4 & 3 & 001111 & 15 & 70 & 57\\
2 & 001122 & 45 & 12 & 8 & 3 & 111111 & 1 & 141 & 153\\
2 & 011112 & 30 & 20 & 24\\
2 & 111111 & 1 & 30 & 58\\
2 & 111222 & 10 & 40 & 48\\
\bottomrule
\end{tabular}
\end{center}
The last column of each half gives the determinant valuation for one copy after intersection in~\eqref{eq:intersect}. Both weighted rank sums are $1751$.

\paragraph{Exact elimination.}
We describe \texttt{anc/verify\_lattice.py}. Multiply each matrix in~\eqref{eq:gram} by $p^5$ and start at scale $s=0$. Split off any unit diagonal entry. If only an off-diagonal entry is a unit, add one corresponding generator to the other to obtain a unit pivot at $3$, or take their full binary block at $2$. For a pivot $U$ with cross block $B$, replace the remaining block $C$ by $C-BU^{-1}B^t$. If all entries are divisible by $p$, divide by $p$ and advance $s$ by one. Each pivot splits off an orthogonal summand. Its vectors are independent, and the projections of the other generators onto their span have integral coefficients. Stop when the sum of the pivot sizes equals the known rank. The remaining generators then vanish in the rational space.

A pivot contributes $p^{s-5}U$ to $A_p$ and $p^{5-s}U^{-1}$ to its dual. In the dual basis the original block spans $p^{5-s}\Z_p^{\dim U}$, so the intersection has Gram block $p^{|5-s|}U^{-1}$ after multiplying the dual basis by $p^{(5-s)_+}$, with $x_+=\max(x,0)$. Thus the single line at scale $-1$ moves to scale $1$. Starting modulo $p^{13}$, we divide by $p$ at most six times. Unit pivots preserve precision, leaving at least seven digits where three suffice.

\paragraph{Local data.}
At $2$ the output for $G$ consists of one unary block $2u$, $u\equiv3\bmod8$, and even binary blocks $2^j U$ with $U=\left(\begin{smallmatrix}2a&b\\ b&2c\end{smallmatrix}\right)$, $b$ odd. Denote the numbers with $ac$ even and odd by $H_j$ and $A_j$, respectively. At $3$ the blocks are lines $3^j u$ with $u$ a unit. Write $R_j$ for their number and $\nu_j$ for the number with $u\equiv-1\bmod3$. One choice of pivots gives
\begin{center}
\begin{tabular}{c|rrrrrr}
\toprule
$j$ & 0 & 1 & 2 & 3 & 4 & 5\\
\midrule
$H_j$ & 450 & 24 & 206 & 20 & 0 & 0\\
$A_j$ & 0 & 30 & 114 & 30 & 0 & 1\\
$R_j$ & 1043 & 281 & 281 & 145 & 1 & 0\\
$\nu_j$ & 535 & 147 & 148 & 87 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
Only $H_j+A_j$, $A_j\bmod2$, $R_j$ and $\nu_j\bmod2$ enter the densities. Thus
\[
 v_2(D)=1+2\sum_j j(H_j+A_j)=1699,\qquad
 v_3(D)=\sum_j jR_j=1282.
\]
This proves the determinant assertion, since $G$ is positive definite and unimodular elsewhere.

\section{Explicit local densities}\label{sec:factors}
\paragraph{Primes $p\ge5$.}
Write $\chi_p$ for the quadratic character modulo $p$, extended by zero. Then
\begin{equation}\label{eq:good}
 \beta_p^*(n)=
 \begin{cases}
  1+\chi_p(-n)p^{-875},&p\nmid n,\\
  1-p^{-1750},&p\mid n,
 \end{cases}
 \qquad
 \beta_p(n)=\sum_{j=0}^{\lfloor v_p(n)/2\rfloor}p^{-1749j}\beta_p^*(n/p^{2j}).
\end{equation}
Indeed, every nonzero solution modulo $p$ lifts smoothly, with $p^{r-1}$ lifts at each step. For a nonsingular form of odd rank $r=2h+1$ with matrix $G/2$, the number of solutions modulo $p$ is
\[
 p^{r-1}+\chi_p((-1)^h n\det(G/2))p^h.
\]
To see this, use additive orthogonality and diagonalize. With $\tau=\sum_{x\bmod p}\exp(2\pi i x^2/p)$ each nonzero frequency $t$ contributes $\chi_p(t)\chi_p(\det(G/2))\tau^r$ before the target phase. Summing against the phase contributes $\chi_p(-n)\tau$, and $\tau^2=\chi_p(-1)p$ by character orthogonality. Here $h=875$ and $D/2^r$ is a rational square. Removing the zero vector when $p\mid n$ gives the first formula. The second follows from~\eqref{eq:primitive}.

\paragraph{Fourier expansion at the two remaining primes.}
Let $e_d(t)=\exp(2\pi i t/d)$ and define
\[
 c_{p^k}(t)=\sum_{a\bmod p^k}^{\times}e_{p^k}(-at)
 =p^k\mathbf1_{p^k\mid t}-p^{k-1}\mathbf1_{p^{k-1}\mid t}.
\]
The superscript indicates summation over units. For $k\ge1$ set
\begin{equation}\label{eq:T}
 T_p(k,n)=\sum_{a\bmod p^k}^{\times} e_{p^k}(-an)
 \left(p^{-kr}\sum_{x\bmod p^k}e_{p^k}(af(x))\right).
\end{equation}
Grouping frequencies by their exact conductor shows that the normalized count modulo $p^K$ in~\eqref{eq:local} is $1+\sum_{k=1}^K T_p(k,n)$. The average in parentheses factors over the orthogonal blocks. We evaluate it below, obtaining
\begin{equation}\label{eq:bad}
 \beta_2(n)=1+\sum_{k=1}^{v_2(n)+3} T_2(k,n),\qquad
 \beta_3(n)=1+\sum_{k=1}^{v_3(n)+1} T_3(k,n).
\end{equation}
In both cases~\eqref{eq:primitive} gives the indivisible factor.

\paragraph{The prime $2$.}
Write $S_2(k)=\sum_j(H_j+A_j)(k-j)_+$. Then $T_2(1,n)=0$ and for $k\ge2$,
\begin{equation}\label{eq:two}
 T_2(k,n)=\frac{(-1)^{(k-5)_+}}{2^{S_2(k)+\lfloor k/2\rfloor}}
 \begin{cases}
 c_{2^k}(n)+c_{2^k}(n-3\cdot2^{k-2}),& k\text{ even},\\
 c_{2^k}(n-3\cdot2^{k-3}),& k\text{ odd}.
 \end{cases}
\end{equation}
For a binary block at scale $j$, put $\ell=(k-j)_+$. The normalized average for the unscaled polynomial $ax^2+bxy+cy^2$ at any odd frequency modulo $2^\ell$ is $2^{-\ell}(-1)^{ac\ell}$. At $\ell=1$ this follows by counting four pairs. For $\ell\ge2$, summing the top bits of both variables cancels all pairs except those with both coordinates even, since $b$ is odd. This gives a factor $1/4$ times the average two levels lower, with the level-zero average equal to one. The product of the signs is $(-1)^{(k-5)_+}$ by the table.

The unary polynomial is $ux^2$, $u\equiv3\bmod8$. For odd frequency $a$ its normalized average vanishes at $k=1$. It is $2^{-k/2}(1+i^{3a})$ at even $k\ge2$ and $2^{-(k-1)/2} e_8(3a)$ at odd $k\ge3$. Check $k=2,3$ directly. For $k\ge4$, translation by $2^{k-2}$ cancels the odd terms and the even terms give half the average two levels lower. Multiplying these averages and summing over $a$ gives~\eqref{eq:two}. All terms with $k>v_2(n)+3$ vanish by the divisibility conditions in $c_{2^k}$.

\paragraph{The prime $3$.}
Put
\[
 S=\sum_j R_j(k-j)_+,\quad J=\{0\le j\le4:j<k,\ k-j\text{ odd}\},\quad
 O=\sum_{j\in J}R_j,\quad E=\sum_{j\in J}(R_j-\nu_j).
\]
For $d=3^{k-1}$ we have
\begin{equation}\label{eq:three}
 T_3(k,n)=
 \begin{cases}
 (-1)^{E+O/2}3^{-S/2}c_{3^k}(n),&O\text{ even},\\
 (-1)^{E+(O+1)/2}3^{-(S-1)/2}d\,\chi_3(-n/d),&O\text{ odd},\ d\mid n,\\
 0,&O\text{ odd},\ d\nmid n.
 \end{cases}
\end{equation}
Indeed the unit coefficient in $f$ is $u/2$ on a line with Gram unit $u$, so its character is negative precisely for $u\equiv1\bmod3$. At conductor $3^\ell$, the normalized unary average for unit coefficient $b$ and unit frequency $a$ is $3^{-\ell/2}$ for even $\ell$ and $3^{-\ell/2}i\chi_3(ab)$ for odd $\ell$. The level-one sum gives this directly, and summation over the top digit for $\ell\ge2$ gives one third of the average two levels lower. Taking $\ell=(k-j)_+$ gives the product $3^{-S/2}i^O(-1)^E\chi_3(a)^O$. For odd $O$, the remaining sum over units vanishes unless $d\mid n$, in which case it is $d\,i\sqrt3\,\chi_3(-n/d)$ by grouping units modulo three. This proves~\eqref{eq:three}, including the cutoff in~\eqref{eq:bad}.

\paragraph{Size of the factors.}
The $450$ binary blocks at scale zero give $|T_2(k,n)|\le 2^{-449k}$, and the $1043$ unit lines give $|T_3(k,n)|\le3^{-1041k/2}$. Thus both exceptional densities are uniformly within $1/4$ of one, even after the subtraction in~\eqref{eq:primitive}. For $p\ge5$, both factors are $1+O(p^{-875})$ uniformly by~\eqref{eq:good}, and each is at least $1-p^{-875}$. This proves the product bounds and completes Theorem~\ref{th:asym}.

\paragraph{Dependence on the residue class.}
For either product $\mathfrak S(n)$ in Theorem~\ref{th:asym} we have, for all $n\ge1$,
\begin{equation}\label{eq:fluct}
 \left|\mathfrak S(n)-1-\frac{\chi_3(-n)}{3^{521}}
             -\frac{(-1)^{n(n+1)/2}}{2^{954}}\right|<2^{-1340}.
\end{equation}
Indeed, the first corrections are $T_3(1,n)$ and $T_2(2,n)$ from~\eqref{eq:three} and~\eqref{eq:two}, respectively. The tails at $2$ and $3$ are bounded by $2^{-1346}$ and $2\cdot3^{-1041}$ by the preceding geometric estimates. The adjustments in~\eqref{eq:primitive} cost at most $2p^{-1749}$ at each of these primes. For $p\ge5$ the deviation of either factor from one is at most $2p^{-875}$, and $2\sum_{m\ge5}m^{-875}<2^{-2029}$ by integral comparison. Expanding the product gives~\eqref{eq:fluct}, since the product of the two displayed corrections has magnitude at most $3^{-521}2^{-954}$. In particular the classes $1$ and $2$ modulo $3$ give disjoint ranges separated by a positive gap. Neither count divided by $\mathcal C n^{1749/2}$ tends to a single constant as $n\to\infty$.

\paragraph{Example and verification.}
At $n=1$ the two exceptional factors are $\beta_2(1)=1-2^{-954}$ and $\beta_3(1)=1-3^{-521}$. The script \texttt{anc/densities.py} evaluates the factors as rational numbers. Its self-test computes the finite distributions independently by cyclic convolution, comparing every target residue through moduli $2^6$ and $3^5$ with the partial sums of~\eqref{eq:T}. Both scripts require only Python~3.9 or later and its standard library.

\newpage
\begingroup\small\raggedright

\endgroup
\end{document}